\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.03in,top=.91in,bottom=.93in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\e}{\mathrm e}

\newcommand{\Lapl}{\mathcal L}
\newcommand{\para}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\hypersetup{pdftitle={A sharp logarithmic window threshold for prescribed Beurling zeros},pdfauthor={Robert Barritz}}
\begin{document}
\begin{center}
{\Large\bfseries A sharp logarithmic window threshold\\[2pt] for prescribed Beurling zeros\par}
\vspace{6pt}Robert Barritz\par
Prepared with substantive AI assistance\par
{\small Preprint $\cdot$ Version 2 $\cdot$ 26 November 2026}
\end{center}

\noindent\textbf{Abstract.}
Fix a nonempty finite multiset of Beurling zeta zeros in the open critical strip, closed under conjugation, with rightmost real part \(1/2<B<1\). Under the integer count \(N(x)=ax+O(x^B)\) and with only a simple pole at 1 in the right half-plane, the sharp width for detecting the rightmost zeros in the centered prime ramp is logarithmic in \(U=\log x\). An earlier result gives detection on every sufficiently late logarithmic window in the liminf-sup sense. For any positive width rule with \(\liminf H(U)/\log U=0\), we construct one discrete system with exactly the given zeros and multiplicities. On arbitrarily late windows of the prescribed width, its Chebyshev error and centered ramp are simultaneously \(O(1+u\log(2+u))\). Its integer error is \(O_\epsilon(x^B(1+\log x)^{-1+\epsilon})\), and no smaller power exponent is possible. The construction combines a single Gaussian cutoff for all zeros with a comparison system sharing the same common primes.

\para{Assurance status} The finite-divisor result is provisional. Two AI reviewers reconstructed both directions on successive finite-divisor drafts, including the integer count for the constructed system. Finite checks cover selected identities and examples. Detection and exclusion of smaller integer exponents use two results from the predecessor that are themselves provisional. The construction also uses a published discretization theorem. No qualified human mathematical examination is documented.

\section{A logarithmic threshold}
A logarithmic window of width \(c\log U\) in \(u=\log x\) corresponds to \([Y,Y(\log Y)^c]\) in \(x\), with \(Y=\exp U\). Version~1 treated a single simple real zero at \(3/4\) \cite{vone}. Here the zero multiset is fixed first. We ask whether each shorter width rule permits one system with that exact multiset and with small prime and integer errors simultaneously.

A discrete Beurling prime system is a sequence of generalized primes greater than one tending to infinity. Products are counted with their formal multiplicities in the integer count \(N(x)\). Its zeta function is the Euler product \(\zeta(s)=\prod_p(1-p^{-s})^{-1}\) in \(\Re s>1\). Write \(\psi(x)=\sum_{p^k\le x}\log p\), and \(R(x)=x\int_1^x\psi(y)y^{-2}\,dy\). Center the ramp \(G(x)=R(x)-x(\log x-c)\) by removing the full contribution of the pole at 1 as in \cite[Proposition 3]{landau}. Explicitly, if \(\zeta(s)=a/(s-1)+a_0+O(s-1)\), then \(c=1+a_0/a\): the double and simple pole coefficients of \((-\zeta^\prime/\zeta)(s)/[s(s-1)]\) at 1 are \(1\) and \(-c\). For the system constructed below \(c=\int_1^\infty(y-\psi(y))y^{-2}\,dy\).

Write \(\mathcal Z\) for the set of distinct locations in the prescribed multiset, \(k_\rho\) for the positive integer multiplicity at \(\rho\), and \(J=\sum_\rho k_\rho\) for the total multiplicity. All sums and products indexed by \(\rho\) run over distinct locations. Put
\[
 B=\max_\rho\Re\rho,\qquad A_\rho=\frac{k_\rho}{\rho(1-\rho)},\qquad
 C_{\rm det}=\max_{\Re\rho=B}|A_\rho|.
\]

\begin{theorem}\label{main}
Fix nonempty finite data \((\mathcal Z,k_\rho)\) in \(0<\Re s<1\), invariant under conjugation including multiplicities, with \(1/2<B<1\). Consider systems for which \(N(x)=ax+O(x^B)\), \(a>0\), and whose zeta function is meromorphic in \(\Re s>0\) with precisely the prescribed zeros and one simple pole at 1. For any finite-valued \(H:[1,\infty)\to(0,\infty)\), the assertion
\[
 \liminf_{U\to\infty}\sup_{U\le u\le U+H(U)} \e^{-Bu}|G(\e^u)|\ \ge\ C_{\rm det}
 \quad\text{for every such system}
\]
holds exactly when \(\liminf_{U\to\infty}H(U)/\log(2+U)>0\).
When the lower limit is zero, there is such a system with strictly increasing primes and a sequence \(U_n\to\infty\) satisfying
\begin{equation}\label{quiet}
 |\psi(\e^u)-\e^u|+|G(\e^u)|\ll 1+u\log(2+u)
 \quad(U_n\le u\le U_n+H(U_n)).
\end{equation}
The bound in \eqref{quiet} holds throughout \([U_n,U_n+L_n]\), where \(L_n=\max\{1,H(U_n),\sqrt{\log U_n}\}\to\infty\). The same system satisfies
\begin{equation}\label{integer}
 N(x)=ax+O_\epsilon\!\left(x^B(1+\log x)^{-1+\epsilon}\right)
 \qquad(\epsilon>0).
\end{equation}
No power exponent below \(B\) is admissible in its integer error. The system may depend on the divisor and \(H\); all constants and onsets may depend on these fixed data.
\end{theorem}

\newtheorem{imported}{Imported proposition}
\begin{imported}[Logarithmic detection, {\cite[Proposition 3]{landau}}]\label{detect}
Under the divisor, centering and integer-count hypotheses of Theorem~\ref{main}, for each fixed \(c_0>0\),
\[
 \liminf_{U\to\infty}\sup_{U\le u\le U+c_0\log(2+U)}
 \e^{-Bu}|G(\e^u)|\ge C_{\rm det}.
\]
\end{imported}
The predecessor gives this result provisional status on the basis of a written proof. For the forward implication, choose \(c_0>0\) below the lower width ratio. The interval in the proposition is then contained in the prescribed window for every sufficiently large \(U\). The logarithmic derivative has residue \(-k_\rho\) at \(\rho\), so the ramp residue is \(A_\rho\). The proposition isolates each rightmost residue, giving \(C_{\rm det}\). The sharpness assertion here concerns window width. That proposition assumes distinct primes. Its proof extends to repeated primes counted with multiplicity: the Euler product still gives \(|\log\zeta(2+it)|\le\log\zeta(2)<\infty\) on its Euler-product branch, since \(N(x)=O(x)\). The disk estimate and ramp inversion then use only this bound, the finite divisor and the assumed integer error. The resulting polynomial envelope lets a band-limited kernel isolate the residue on logarithmic windows.
\para{Strategy for the converse} The earlier converse \cite[Theorem 2(2)]{landau} gave \eqref{quiet} and \eqref{integer} for lower width ratio zero relative to \(\log\log(10+U)\). There the perturbation was bounded by its maximum throughout a region of length comparable to \(U\). We concentrate the perturbation into effective length \(O(\sqrt{U/\Omega})\), for a frequency \(\Omega\) tending to infinity. The width scale comes from two requirements. Removing the first \(m\) pairs of frequencies costs at most \(\exp(O(m))\), which is \(U^{o(1)}\) for \(m=o(\log U)\). The surviving frequencies escape every fixed band if \(m/L\to\infty\), where \(L\) is the enlarged width. The construction can meet both constraints when \(L=o(\log U)\). The obstruction at positive lower width ratio comes from Imported Proposition~\ref{detect}. This closes the range between the \(\log\log U\) and \(\log U\) scales left open in \cite[Section 6]{landau}. The crux is turning that cost into the summable mass in \eqref{cost}. The exact interpolation in Lemma~\ref{arc} gives the stronger absolute errors in \eqref{quiet}. Using the same discrete common primes in two systems then transfers this saving to \(N(x)\). For a fixed divisor a single cutoff suppresses the whole real exponential sum \(S(u)=\sum_\rho A_\rho\e^{\rho u}\). Section~4 bounds its differentiated terms before summing, including any lower zeros. Section~5 uses a reference exponent strictly between \(1/2\) and \(B\).

\section{An exact plateau with missing low frequencies}
The parameters \(T,h,m\) below describe the block scale, arc data and removed modes. The proof of \cite[Proposition 3]{landau} uses these letters for its bandwidth, half-width and kernel order. Write \(P_m\) for the orthogonal projection onto the modes \(|k|\le m\) of the circle, with normalized Lebesgue measure.
\begin{lemma}\label{arc}
For \(0\le h\le1\) and \(m\ge1\) there is a smooth real \(2\pi\)-periodic \(V\) with \(P_m V=0\), \(V(t)=\exp(ht^2)\) on \([-1,1]\), and
\(\sum_k(1+|k|)^2|\widehat V(k)|\le \exp(Cm)\) for an absolute constant \(C\).
\end{lemma}
\begin{proof}
Extend the arc data by a fixed smooth cutoff supported inside \((-\pi,\pi)\), identically one on a neighborhood of \([-1,1]\). Call the result \(f\). Its \(C^4\) norm is uniformly bounded. Fix a smooth \(w\ge0\) vanishing on a neighborhood of the arc and at least one on \(I=[3/2,5/2]\).

Here is an elementary restriction estimate. If \(p\) is a trigonometric polynomial of degree \(m\), then \(z^m p(t)\), \(z=\exp(it)\), is an ordinary polynomial of degree at most \(n=2m\) in \(z\). Partition \(I\) into \(n+1\) equal cells. In the middle half of cell \(j\), choose \(t_j\) with
\(|p(t_j)|\le[2(n+1)\int_I|p|^2\,dt]^{1/2}\) by averaging. The chord between nodes \(i,j\) has length at least \(|i-j|/[\pi(n+1)]\). In Lagrange interpolation each numerator factor on the unit circle has modulus at most two. Hence the sum of the absolute values of the basis polynomials is at most
\[
 [2\pi(n+1)]^n\sum_{j=0}^n\frac1{j!(n-j)!}
 =\frac{[4\pi(n+1)]^n}{n!}\le (8\pi\e)^n .
\]
It follows that \(\int w|p|^2\ge\exp(-C_1m)\|p\|_2^2\), with circle normalization absorbed into \(C_1\). This fixed-arc estimate is also a consequence of the Tur\'an--Nazarov inequality \cite{nazarov}.

On the range of \(P_m\), the operator \(p\mapsto P_m(wp)\) has this positive quadratic form. Its inverse has norm at most \(\exp(C_1m)\). Solve \(P_m(wp)=P_m f\) and put \(V=f-wp\). Conjugation commutes with the equation and the solution is unique, so \(V\) is real. It has the prescribed arc and all required zero coefficients. By Cauchy--Schwarz on the \(2m+1\) frequencies, \(\|p^{(j)}\|_\infty\le(1+m)^j\sqrt{2m+1}\|p\|_2\) for \(0\le j\le4\). Four integrations by parts give \(|\widehat V(k)|\le\|V^{(4)}\|_\infty |k|^{-4}\) for \(k\ne0\). The claimed sum follows since \(\sum_{k\ne0}|k|^{-2}<\infty\).
\end{proof}

\section{Compact Gaussian blocks}
Choose \(U_n\to\infty\) with \(U_{n+1}>4U_n\) and \(H(U_n)/\log U_n\to0\). Such choices can be made past each previous bound by the definition of the lower limit. Below \(U=U_n\). Set \(T=\log U\) and
\[
 L=\max(1,H(U),\sqrt T),\quad
 m=\lceil\sqrt{LT}\rceil,\quad \Omega=m/(8L),\quad
 D=U/\Omega,\quad X=U+L/2 .
\]
Then \(L/T\to0\), \(m/T\to0\), \(\Omega\to\infty\), and \(D\to\infty\). In particular \(h=64L^2/D=8Lm/U=o(1)\). Discard finitely many centers so \(0<h\le1\). Choose \(0\le\chi\le1\) smooth, identically one on \([-1/10,1/10]\) and supported in \([-1/5,1/5]\). For \(y=u-X\), define
\[
 F_U(u)=\chi(y/U)\exp(-y^2/D)\, V\big(y/(8L)\big),
 \qquad b(u)=1-\sum_n F_{U_n}(u).
\]
The blocks \(F_U\) have disjoint supports; these are subsets of \([3U/4,5U/4]\) for large \(U\). On \([U,U+L]\), \(|y/(8L)|\le1/16\), so the Gaussian cancels its exact reciprocal and \(F_U=1\) on a neighborhood of this closed window. There \(b=b'=b''=0\). Taking the arc value \(1\) instead (use Lemma~\ref{arc} with \(h=0\)) leaves \(0\le b(u)=1-\exp(-y^2/D)\le L^2/(4D)=o(1)\) on this window. With the ramp formula in Section~4 this already gives \(\sup \e^{-Bu}|G(\e^u)|=o(1)\). Exact compensation also cancels the first two derivatives, yielding the absolute bounds for both errors in \eqref{quiet}. Each block also satisfies
\begin{equation}\label{der}
 |F_U^{(j)}(u)|\le \exp(C_2m)\exp(-y^2/(2D)),\qquad 0\le j\le2 .
\end{equation}
Indeed the derivatives of the Gaussian are a fixed polynomial in \(y/\sqrt D\) times the Gaussian and a power of \(D^{-1/2}\). The other factors cost at most a fixed constant times the coefficient bound of Lemma \ref{arc}, since \(L,D,U\ge1\).

\para{Entire continuation after truncation}
Use the Laplace convention \(\int_0^\infty \e^{-su}b(u)\,du\).
For \(|s|\le R\) the full-line transform of the uncut Gaussian times \(\exp(i\xi y)\) is
\[
 \sqrt{\pi D}\exp\!\left(-sX+D(s-i\xi)^2/4\right).
\]
Each surviving harmonic has \(|\xi|=|k|/(8L)>\Omega\). Once \(\Omega>2R\) the real exponent is bounded by \(RX+D[R^2-(\Omega-R)^2]/4\). Since \(D\Omega^2=U\Omega\) and \(X/U\to1\), it is at most \(-cU\Omega\) eventually for fixed \(R\). In subtracting the full-line tails, \(|y|\ge U/10\). Eventually \(R|y|\le y^2/(2D)\). Reserving a quarter Gaussian to integrate gives a tail bound \(C\sqrt D\exp(RX-U^2/(400D))\), uniform in \(\xi\). Here \(U^2/D=U\Omega\) as well. The cutoff includes removal of the negative half-line. Absolute convergence of the Fourier series permits termwise integration. Summing both estimates with Lemma \ref{arc} gives
\(\sup_{|s|\le R}|\Lapl F_U(s)|\le \exp(-2U)\) eventually. The compactly supported transforms therefore sum normally on every fixed disk. On \(\Re s>0\), disjoint support and \eqref{der} give absolute integrability against \(\exp(-\Re(s)u)\), since \(\exp(C_2m)=U^{o(1)}\). Consequently \(\Lapl b(s)=1/s+\text{entire}\).

\section{Prime densities for the prescribed divisor}
Put
\[
 S(u)=\sum_\rho A_\rho\e^{\rho u},\quad E_0(u)=\sum_\rho k_\rho\e^{\rho u},
 \qquad g=bS,\quad d=g-g'.
\]
Conjugation invariance makes both sums real, and \(S'-S''=E_0\). Choose a common large cutoff \(u_0\) in a gap between blocks and retain windows to its right. The finitely many earlier blocks remain in \(b\). Their transform contributions are entire and their supports lie below the cutoff for both densities. For this cutoff the target and baseline complete prime-power densities in logarithmic coordinates are
\[
 q_1(u)=\mathbf1_{u\ge u_0}(\e^u-d'(u))/u,\qquad
 q_0(u)=\mathbf1_{u\ge u_0}(\e^u-E_0(u))/u .
\]
The corresponding primary densities are \(p_i(u)=\sum_{k\le u/u_0}\mu(k)q_i(u/k)/k^2\), zero below \(u_0\). Inverting gives \(q_i(u)=\sum_{k\le u/u_0}p_i(u/k)/k^2\). On a late block \(u\asymp U\) and \(\exp(C_2m)=U^{o(1)}\), so \eqref{der} gives \(|d^\prime(u)|\ll\e^{Bu}U^{o(1)}=o(\e^u)\) uniformly there. Off the blocks \(d^\prime=E_0\). In both bounds \(e^{-Bu}|S^{(j)}(u)|\le\sum_\rho |A_\rho||\rho|^j\) for \(0\le j\le2\). The finite sums are fixed before \(u_0\) is chosen. Thus \(q_i(u)\asymp \e^u/u\) above a sufficiently large cutoff. The terms \(k\ge2\) in primary inversion are \(O(\e^{u/2}\log(2+u)/u)\). Increasing \(u_0\) yields nonnegative \(p_i\asymp \e^u/u\).

\para{Cost at the endpoint}
On the support of a retained block \(F=F_U\), the identity for \(S'-S''\) gives
\[
 u(q_1-q_0)=\sum_\rho \e^{\rho u}
 \big\{k_\rho F+(1-2\rho)A_\rho F'-A_\rho F''\big\}.
\]
Indeed \(g=S-FS\), so the right side is \((FS)'-(FS)''\). A lower zero carries the factor \(\exp(-[B-\Re\rho]u)\) after weighting. Bounding this factor by one, put \(K_{\mathcal Z}=\sum_\rho(k_\rho+|(1-2\rho)A_\rho|+|A_\rho|)\). Then \(u\e^{-Bu}|q_1-q_0|\le K_{\mathcal Z}\max_{0\le j\le2}|F^{(j)}|\), irrespective of the phases of the zeros. The difference vanishes off the blocks. Since \(u\asymp U\) on a block, integrating \eqref{der} yields
\begin{equation}\label{cost}
 \int_{\mathrm{block}}\e^{-Bu}|q_1-q_0|\,du
 \ll U^{-1}\exp(C_2m)\sqrt D\le U^{-1/2+o(1)}.
\end{equation}
Here \(\e^{C_2m}=U^{o(1)}\) and \(\sqrt D=\sqrt{U/\Omega}\). The constants absorb \(K_{\mathcal Z}\). Geometric spacing makes the sum finite. The mass in every unit interval \([v,v+1]\) is \(O_\epsilon((1+v)^{-1+\epsilon})\): it intersects at most one late block, with \(v\asymp U\). These two bounds also hold with \(q_1-q_0\) replaced by \(p_1-p_0\). Indeed \(|q_1-q_0|\ll_\delta \exp((B+\delta)u)\), and the \(k\ge2\) inversion tail after weighting is \(O_\delta(\exp(-(B-\delta)u/2))\) by \(\sum k^{-2}<\infty\), for \(0<\delta<B\).

\para{Coupling}
Let \(p_c=\min(p_0,p_1)\), \(p_-=(p_0-p_1)_+\), \(p_+=(p_1-p_0)_+\). Use Broucke--Vindas \cite[Theorem 1.2]{bv} separately for the common and minus densities. Their cumulative functions in \(x\) are continuous, vanish at 1, and are \(O(x/\log x)\). For each unbounded component, the continuous-case clause of that theorem gives strictly increasing primes with counting discrepancy at most one and the exponential-sum bound of that theorem. For a bounded component an empty approximant incurs only bounded errors in both estimates. The baseline \(\mathcal P_*=\mathcal P_c\cup\mathcal P_-\) counts any coincidences with multiplicity. The estimates add for \(p_0\).

For the target take the \emph{same} \(\mathcal P_c\) and a quantile discretization \(\mathcal P_+\) of \(p_+\) with bounded counting discrepancy. Choose its levels \(j+\alpha\), \(j\ge0,\ 0<\alpha<1\), strictly below the total mass. Exclude offsets hitting a cumulative value at a common prime position. The excluded set is countable. Distinct levels have distinct first hitting points by continuity, so \(\mathcal P=\mathcal P_c\cup\mathcal P_+\) has strictly increasing primes. All systems have prime sizes bounded away from one.

\para{Prime errors and divisor of the target}
Partial summation of its bounded primary discrepancy gives a weighted error \(O(1+v)\) up to \(\exp(v)\) for primary weights \(\log p\). Summing over the \(O(1+u)\) possible powers, with \(v=u/k\), gives
\[
 \psi(\e^u)=\int_0^u vq_1(v)\,dv+O(1+u\log(2+u))
           =\e^u-d(u)+O(1+u\log(2+u)).
\]
The lower cutoff contributes a constant. With \(\Delta(x)=x-\psi(x)\), the choice of \(c\) gives
\(G(\e^u)=\e^u\int_u^\infty \e^{-v}\Delta(\e^v)\,dv
=g(u)+O(1+u\log(2+u))\) by \((\e^{-v}g(v))'=-\e^{-v}d(v)\). This proves \eqref{quiet}. The boundary term at infinity vanishes because \(g=O_\delta(\exp((B+\delta)u))\) for every \(\delta>0\) and \(B<1\). This \(c\) agrees with the Laurent centering in Section~1: the displayed formula for \(G\) has growth of exponent \(<1\), hence removes the full pole at 1.

In initial absolute convergence, \(\Lapl g(s)=\sum_\rho A_\rho\Lapl b(s-\rho)\). The entire remainder for \(b\) may be shifted termwise because the sum is finite. On \(|s|\le R\) it suffices to use the block estimates on the fixed disk of radius \(R+\max_\rho|\rho|\). Thus \(\Lapl g\) has a simple pole with residue \(A_\rho\) at each distinct \(\rho\), even when \(k_\rho>1\). Now \(\Lapl d=(1-s)\Lapl g+g(0)\) and \(-\zeta'/\zeta=s\Lapl[\psi(\e^\cdot)]\) on \(\Re s>1\). Since \(-\rho(1-\rho)A_\rho=-k_\rho\),
\[
 -\zeta'/\zeta=\frac{1}{s-1}-\sum_\rho\frac{k_\rho}{s-\rho}
       +\text{a holomorphic function on }\Re s>0 .
\]
The discretization error has holomorphic transform there by its polynomial bound. Integrating the holomorphic remainder on this simply connected half-plane and matching the integration constant gives \(\zeta(s)=\exp(\Phi(s))\prod_\rho(s-\rho)^{k_\rho}/(s-1)\) with \(\Phi\) holomorphic. This realizes all prescribed orders, including zeros with \(\Re\rho\le1/2\).

\section{Counting the integers of the same system}
\para{Baseline integer estimate}
For total multiplicity \(J\), use the auxiliary reference from \cite[Section 5]{landau},
\[
 q_{\rm ref}(u)=\frac{\e^u-E_0(u)+(J-1)\e^{-u}}{u},\qquad
 Z_{\rm ref}(s)=\frac{\prod_\rho(s-\rho)^{k_\rho}}{(s-1)(s+1)^{J-1}}.
\]
The numerator of \(q_{\rm ref}\) has zero constant term at \(u=0\). Frullani's integral gives \(\exp(\Lapl q_{\rm ref})=Z_{\rm ref}\) for \(\Re s>1\). Only the truncated \(q_i,p_i\) require positivity. The difference \(q_0-q_{\rm ref}\) is bounded near zero and equals \(-(J-1)\e^{-u}/u\) beyond the cutoff, so its transform is bounded on fixed positive strips.

Let \(d\mu_*\) be the signed difference between the baseline primary counting measure and its continuous comparison in the \(x\) variable. For fixed \(t\), put \(E(x,t)=\int_{[1,x]} y^{-it}\,d\mu_*(y)\). The exponential-sum estimates on the two components give \(E(x,t)\ll\sqrt x+\sqrt{x\log(2+|t|)/\log(1+x)}\). Partial summation against the real weight \(x^{-\sigma}\) gives
\[
 \int_{[1,\infty)} x^{-\sigma-it}\,d\mu_*(x)
 =\sigma\int_1^\infty E(x,t)x^{-\sigma-1}\,dx
 \ll_{\sigma_0}1+\sqrt{\log(2+|t|)}
\]
for \(\sigma_0\le\sigma\le2,\ \sigma_0>1/2\), with the left integral understood as an improper integral. The boundary term at infinity vanishes since \(x^{-\sigma}E(x,t)\to0\) for fixed \(t\). Bounded counting discrepancy separately gives analytic continuation of the primary difference via integration by parts against \(x^{-s}\). Both continuous and discrete prime powers of order at least two converge absolutely there since \(2\sigma_0>1\) and prime sizes are bounded away from 1. Thus the baseline zeta is the rational \(Z_{\rm ref}\) times a holomorphic exponential on this strip. The rational function has equal numerator and denominator degrees and is bounded at large heights. It follows that the baseline zeta is \(O_{\sigma_0,\kappa}((1+|t|)^\kappa)\) there for \(|t|\ge2\) and every \(\kappa>0\). The residue \(a_*\) at 1 is positive by conjugation, \(1-\rho>0\) for real zeros, and the real exponential correction.

Choose \(\eta=(B+1/2)/2\), then \(1/2<\sigma_0<\eta\) and \(0<\kappa<\eta-\sigma_0\). Thus \(\eta<B\) throughout the stated range. As in \cite[Section 3]{landau}, Perron inversion for \(\int_1^x N_*(y)\,dy\) has kernel \(x^{s+1}/[s(s+1)]\). Shift its forward and backward unit differences to \(\Re s=\sigma_0\). The only pole crossed contributes \(a_*x+O(1)\). The numerator difference is \(O(x^{\sigma_0}\min(1+|t|,x))\), by the mean value integral and the separate bounds on the two powers. Splitting at \(|t|=x\) gives \(O(x^{\sigma_0+\kappa})\). Monotonicity sandwiches \(N_*(x)\) between the two differences, hence \(N_*(x)=a_*x+O(x^\eta)\).

\para{Integer estimate for the target}
Let \(\nu\) be the signed prime-power measure of the added primes minus that of the removed primes, with mass \(1/k\) at \(k\log p\). Define \(\lambda(dv)=\e^{-Bv}|d\nu(v)|\). Its total mass \(M\) is finite. The primary part of the total variation is dominated by the sum of the two positive counting measures, whose comparison densities sum to \(|p_1-p_0|\). For either component the counting discrepancy and its left limits are bounded. On \([v,v+1]\) the two endpoint terms in partial summation against \(\e^{-Bt}\) are \(O(\e^{-Bv})\), as is the integral of the discrepancy against \(B\e^{-Bt}\,dt\). Using the left limit at the lower endpoint includes its atom. The same calculation on the half-line costs \(O(1)\). For \(k\ge2\) the unit-interval mass is \(O((1+v)\exp(-(B-1/2)v))\): there are \(O(1+v)\) possible powers and each prime size is at most \(\exp((v+1)/2)\). Together with \eqref{cost} this proves both \(M<\infty\) and
\(\lambda([v,v+1])\ll_\epsilon(1+v)^{-1+\epsilon}\).

Write \(\exp_*\) for the additive convolution exponential, including \(\delta_0\). Then \(\xi=\exp_*\nu\) has weighted variation dominated by \(\Lambda=\exp_*\lambda\), of total mass \(\e^M\). Exact cancellation of the common primes in the ratio of the Euler products gives \(N(\e^u)=\int_{[0,u]}N_*(\e^{u-v})\,d\xi(v)\) by uniqueness of Laplace transforms of the integer measures on \(\Re s>1\). The weight turns convolution products into products of the weighted measures, so the series for the quotient converges in weighted total variation. The main coefficient \(a=a_*\int_0^\infty \e^{-v}\,d\xi(v)>0\), since the integral is the exponential of a finite real number. Substitution bounds the absolute remainder by a constant times
\begin{equation}\label{transfer}
 \e^{Bu}\left(\int_{(u,\infty)}\e^{-(1-B)(v-u)}d\Lambda(v)
 +\int_{[0,u]}\e^{-(B-\eta)(u-v)}d\Lambda(v)\right).
\end{equation}
Both kernels in \eqref{transfer} are bounded by one. Finiteness of \(\Lambda([0,\infty))\) gives the endpoint \(O(x^B)\). Both decay rates are strictly positive since \(1/2<\eta<B<1\).

For the saving in \eqref{integer}, take \(0<\epsilon<1\). If \(k\) nonnegative summands have sum in \([v,v+1]\), one is at least \(v/k\). For each choice of the large summand, fix the sum \(z\) of the others. The chosen coordinate must lie in \([v-z,v+1-z]\cap[v/k,\infty)\). If nonempty, this interval has length at most one and left endpoint at least \(v/k\). The other coordinates contribute at most \(M^{k-1}\), and \(k(1+v/k)^{-1+\epsilon}\le k^2(1+v)^{-1+\epsilon}\). Hence
\[
 \lambda^{*k}([v,v+1])\ll_\epsilon k^2(1+v)^{-1+\epsilon}M^{k-1}.
\]
Summing with \(1/k!\) costs \((1+M)\e^M\). The atom of order zero causes no problem near the origin. Apply this unit-interval estimate to \eqref{transfer}, using geometric summation on \(v\ge u/2\) and the finite total mass on \(v<u/2\). This proves \eqref{integer}; larger \(\epsilon\) follow by weakening.

\para{Excluding a smaller power} Suppose \(N(x)=ax+O(x^\theta)\) for some \(\theta<B\). Choose \(\sigma_1<B\) greater than \(0,\theta\) and every real part strictly below \(B\). Finiteness of the divisor permits this choice. Here we use the contour shift from \cite[Corollary 4]{landau}, also provisional on the written-proof route. Under the hypothesized smaller integer error it yields
\[
 \e^{-Bu}G(\e^u)=P(u)+O(\e^{-(B-\sigma_1)u}),\qquad
 P(u)=\sum_{\Re\rho=B} A_\rho \e^{i(\Im\rho)u}.
\]
The ordinates in this sum are distinct because multiplicities were combined first. On every interval of length \(L\), the mean of \(|P|^2\) equals \(\sum_{\Re\rho=B}|A_\rho|^2+O_{\mathcal Z}(1/L)\): a cross integral divided by \(L\) has modulus at most \(2/(L|\Im\rho-\Im\rho'|)\) before the coefficients. The diagonal sum is positive. But \eqref{quiet} makes \(\e^{-Bu}G(\e^u)\) uniformly small on the selected intervals with \(L_n\to\infty\). This contradiction completes the proof.

\section{Worked example and scope}
\para{The simple conjugate pair at \(3/4\pm i\)} Set \(\rho=3/4+i\). Writing \(A=A_\rho\), one has
\[
 A=(304+128i)/425,\qquad (1-2\rho)A=(104-672i)/425.
\]
Then \(g=2b\Re(A\e^{\rho u})\), \(E_0=2\e^{3u/4}\cos u\), and the absolute variation bound is
\[
 u\e^{-3u/4}|q_1-q_0|\le
 2\left(|F|+\tfrac85 |F'|+\tfrac{16}{5\sqrt{17}}|F''|\right).
\]
It applies even if every eligible left endpoint has the same phase. The reference factor is
\((s-\rho)(s-\bar\rho)/[(s-1)(s+1)]\), and our choice \(\eta=5/8\) gives decay rates \(1/4\) and \(1/8\) in \eqref{transfer}. The detection lower bound is \(16/(5\sqrt{17})\). Under a smaller integer exponent the predicted ramp \(2\Re(A\e^{iu})\) has mean square \(512/425\) on each full period, whereas the constructed normalized ramp tends uniformly to zero on the enlarged windows. For the single real zero \(3/4\) of Version~1, \(A=16/3\) and \(J=1\).

The extraction used \(H\) only at the retained \emph{left endpoints}. The Gaussian center \(X=U+L/2\) is an auxiliary point. Only the values \(H(U_n)\) enter the construction. At other points the width rule may be arbitrarily large.
\begin{itemize}
\item For \(H(U)=T/\log T\), \(T=\log U\), one has \(m/T\sim1/\sqrt{\log T}\) and \(\Omega\sim\sqrt{\log T}/8\). This lies beyond the earlier \(\log T\) scale.
\item The same inequalities apply when \(H(U)=T/\ell(U)\) on the selected sequence, however slowly \(\ell(U)\to\infty\). Each transform disk is fixed before the center tends to infinity; the proof gives no numerical onset. Even for the smallest enlarged widths, \(m\gg T^{3/4}\), so the sufficient inequality \(C m\le\epsilon T\) can require very large \(T=\log U\).
\item Even if \(H(U)=\exp(-U^2)\) only at isolated centers and \(H(U)=U^2\) everywhere else, enlargement to \(L\ge\sqrt T\) gives the same counterexample. Arbitrarily clustered favorable centers can be thinned. The conclusion gives quiet windows at arbitrarily large selected left endpoints for one system depending on \(H\).
\item At \(H(U)=cT\) the construction loses the simultaneous limits \(m/T\to0\) and \(m/L\to\infty\). Proposition 3 of \cite{landau} supplies the opposite conclusion there for every fixed \(c>0\).
\end{itemize}

R\'ev\'esz \cite[Theorem 5]{revesz} assumes a nonreal zero strictly to the right of the integer-error exponent. In \cite[Theorem 8 and (50)]{revesz}, a finite symmetric multiset is prescribed to the right of \(r\ge1/2\). For \(r>1/2\) the integer-error exponent is \(r\) and there is an additional pole at \(r\). At \(r=1/2\) the integer estimate holds with every exponent \(1/2+\epsilon\). In (50) the real term \(x^r/r\) is lower order than the prescribed rightmost oscillation. The explicit rightmost terms have positive limiting mean square after normalization, so this construction cannot give \eqref{quiet} on growing windows.

Broucke, Debruyne and R\'ev\'esz \cite[Theorem 3.2]{bdr} construct systems with prescribed zeros. Their general template uses an auxiliary factor \((s/(s-\delta))^M\), \(0<\delta<1/2\). If \(M>0\), the factor changes the divisor at \(\delta\), giving an auxiliary pole when \(\delta\) is disjoint from the prescribed zeros. For one real zero and no prescribed poles one may take \(M=0\): by their (2.7), with \(F_0(x)=\operatorname{li}(x)-\operatorname{li}(x^B)\) in their notation,
\[
 x\log x\, F_0'(x)=\sum_{n\ge1}\frac{(1-B^n)(\log x)^n}{n!\,\zeta_{\mathrm R}(n+1)}>0\qquad (x>1),
\]
where \(\zeta_{\mathrm R}\) is the Riemann zeta function. Their (3.2) then gives the same divisor. Their prime-error term \(-x^B/B+O(x^\delta)\) precludes the simultaneous quiet bounds in \eqref{quiet}. The closest predecessor for the present arithmetic transfer is the shared-prime construction in \cite[Section 5]{landau}. The concentrated, exactly compensated perturbation and its critical weighted mass estimate supply the additional width. For a general fixed multiset their explicit top zero terms likewise have positive limiting mean square after normalization in \(\log x\), by the same cross-term calculation as above (with coefficients \(-k_\rho/\rho\)). Our construction retains the divisor while suppressing both observables on the selected windows. Constants here can depend on the divisor, in particular on the gaps between distinct top ordinates.

\para{Verification and support}
Under the author's own \emph{AI Assisted Mathematical Research Public Release Standard} (AIM-R v2.6, editorial edition 2) \cite{standard}, Theorem~\ref{main} has provisional written-proof status. Robert Barritz directed the investigation. OpenAI Codex drafted the finite-divisor extension. Claude Opus 5.5 and GPT-6 Astra Pro each reviewed both directions and the same-system integer estimate on successive V2 drafts. GPT also reconstructed the two imported arguments. The supplied algebraic checks cover residues, coefficients and parameter inequalities. The asymptotic conclusions rest on the analytic proof. For the single-zero result, Claude Opus 5.5 (Anthropic) reviewed the private first revision and clarified the role of exact Gaussian cancellation. GPT-6 Astra Pro (OpenAI) reviewed the revised V1 argument and identified the single-real-zero case of the closest prior construction. The proof roadmap and worked example follow the author's organization and readability guide \cite{readability}. The V1 source and verification report are archived in \cite{vone}. The support archive \path{beurling-log-windows-v2-support.zip} contains \path{verification-report.pdf}, with the scope and limits of the checks. Original material is dedicated under CC0 1.0 Universal. Report corrections with the version and equation at \url{https://tally.so/r/XxVr7O}.

\end{document}